\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rank}{\operatorname{rank}}
\allowdisplaybreaks[1]
\date{}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\definecolor{accent}{RGB}{151,57,19}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={An introduction to the complex geometry of integers: A guide to the first thirty-eight papers},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the thirty-ninth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\calL}{\mathcal L}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\calD}{\mathcal D}
\newcommand{\calB}{\mathcal B}
\newcommand{\calI}{\mathcal I}
\newcommand{\calM}{\mathcal M}

\newcommand{\res}{\operatorname{Res}}
\newcommand{\dtr}{\operatorname{dtrdeg}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\Ser}[1]{Paper~\cite{p#1}}
\newcommand{\expon}{\mathrm e}
\title[An introduction to the complex geometry of integers]{An introduction to the complex geometry of integers\\[4pt]
\large A guide to the first thirty-eight papers}
\begin{document}
\begin{abstract}
The integers $6$ and $8$ have the same number of proper divisors
greater than one. Their divisors have different incidence relations.
This distinction motivates a survey of thirty-eight papers on the
complex geometry of integers. We start from a sum of regularized
cotangents and follow its residues into entire interpolation, boundary
values and matrix transport. We identify the differential rank of
a family of interpolants with the ordinary rank of its coefficient
vectors. For a normalized sum over multiples we give finite
recovery bounds and show that its exceptional real parameters
above one form a countable dense set whose rational members are
exactly the integers above one. For odd squarefree centres with
the same number of prime factors, at least seven, a four-point
linear rank test separates them precisely when one alone is
divisible by three. In the arithmetic part, a least endpoint for simultaneous
products detects prime pairs. A common interval makes the pole,
monodromy, real-zero, rank and sieve formulas count exactly the same
pairs. We then examine recovery from coefficient prefixes, winding
numbers and traces of based loops. For Gaussian integers, a simple
zero near a prescribed point detects a factor pattern up to an
explicit error. In both prime-pair problems we specify which
estimates are still needed to prove infinitude.
\end{abstract}
\maketitle

\section{One residue, two integers}\label{start}

There are two ways to write $6$ as an ordered product of two integers
exceeding one, namely $2\cdot3$ and $3\cdot2$. There are also two for
$8$, namely $2\cdot4$ and $4\cdot2$. The factors $2,3$ are incomparable
under divisibility, whereas $2$ divides $4$. Squaring gives another
way to see the difference. With $\tau$ the positive divisor function,
\[
  \tau(6)=\tau(8)=4,\qquad \tau(6^2)=9,\qquad \tau(8^2)=7.
\]
A record of the two counts alone cannot predict the effect of squaring.
A record of the divisors and their relations can.

In the \emph{complex geometry of integers} (CGI), the integers in
this example lie on the real axis of the complex plane. We study
analytic functions and differential systems in which those points
carry arithmetic data. The central question is the recovery of the
data after an operation such as taking a residue, forgetting its
value, moving a base point, or passing to a boundary limit.
The punctured plane $\C\setminus\Z$ specifies where a path may run.
The choice of function or connection specifies the arithmetic.
For example, translation by one preserves the punctured plane and
takes the composite integer $4$ to the prime $5$.

\subsection{The kernel}
For $n\ge2$ let
\[
 \beta(n)=\#\{(a,b)\in\Z_{\ge2}^2:ab=n\}=\tau(n)-2.
\]
Set $\beta(0)=\beta(1)=0$ and extend evenly to $\Z$. For $e\ge2$ put
\begin{equation}\label{K}
 K_e(z)=\frac{\pi}{e}\cot\frac{\pi z}{e}
       -\frac1z-\frac1{z-e}-\frac1{z+e},\qquad
 B(z)=\sum_{e\ge2}K_e(z).
\end{equation}
The three subtractions leave the multiples $je$ with $|j|\ge2$.
For positive $m$ the residue of $K_e$ at $m$ is one precisely when
$e\mid m$ and $1<e<m$, and is zero otherwise. Pairing the positive
and negative terms in the partial fractions of the cotangent gives
\begin{equation}\label{partials}
 B(z)=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right)
     =\frac{E'(z)}{E(z)},\qquad
 E(z)=\prod_{n\ge2}(1-z^2/n^2)^{\beta(n)}.
\end{equation}
Indeed, the paired terms are $O_K(n^{-2})$ on each fixed compact set
$K$ for $n$ large, and $\sum\beta(n)n^{-2}=(\zeta(2)-1)^2$.
This also proves local uniform convergence of the product and
justifies its logarithmic derivative.

At $m\ge2$, the support of the poles of $B$ detects compositeness,
the residue gives the number of ordered factorizations, and the
individual summands in \eqref{K} identify the factors. All three
observations can be read from the following small example.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$m$&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
$\res_m B$&0&0&1&0&2&0&2&1&2&0&4\\
$\res_m K_2$&0&0&1&0&1&0&1&0&1&0&1\\
$\res_m K_3$&0&0&0&0&1&0&0&1&0&0&1\\
$\res_m K_4$&0&0&0&0&0&0&1&0&0&0&1\\
\bottomrule
\end{tabular}
\end{center}
At $12$ the fourth contributor is $K_6$. The equality of the two
residues at $6$ and $8$ disappears already in the row for $K_3$.

\subsection{Reading guide}
Numbers in square brackets refer to the papers in series order.
Each section below gives the definitions needed for its main example.
The recovery statements proved here use results of the series as
indicated. The square torus and the projection problem provide
comparisons using different data spaces. For the prime-pair results
one can read Sections~\ref{paired} and~\ref{components} after the
present section, then compare the exact counts there with the error
term in Section~\ref{gaussian}. For questions of uniqueness, compare
the two integers in Section~\ref{boundary} that give the same normalized jump
with the two sets of phases in Section~\ref{sampling} that give the
same spectrum.

\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Section & Data retained & Papers\\
\midrule
\ref{analytic} & Functions, derivatives and interpolation &
 \cite{p1,p5,p6,p9,p14}\\
\ref{boundary} & Jumps, vertical limits and transport &
 \cite{p3,p4,p15,p17}\\
\ref{sampling} & Samples, filters and unlabelled spectra &
 \cite{p7,p8,p10}\\
\ref{powers} & Factors, powers and polynomial arguments &
 \cite{p2,p11,p12,p16}\\
\ref{monodromy} & Local matrices at several base points &
 \cite{p6,p13,p20}\\
\ref{paired} & Finite products and prime pairs &
 \cite{p6,p11,p14,p18,p19}\\
\ref{components} & Components and radial regularity & \cite{p26,p27}\\
\ref{newalgebra} & Coefficients, products and prime factors &
 \cite{p21,p22,p23,p24,p25,p30,p34,p35}\\
\ref{newloops} & Winding numbers, projections and traces &
 \cite{p28,p29,p31,p32,p33}\\
\ref{window} & Scales, time intervals and shrinking discs & \cite{p36,p37,p38}\\
\bottomrule
\end{tabular}
\end{center}

\section{From a pole to an entire function}\label{analytic}

An entire function can carry the same integer data as \eqref{partials}
in its values. Put $\sinc z=\sin(\pi z)/(\pi z)$, with $\sinc 0=1$.
For a finitely supported complex vector $c=(c_j)_{j\in\Z}$ set
\[
 b_c(m)=\sum_j c_j\beta(m+j),\qquad
 A_c(z)=\sum_{m\in\Z} b_c(m)\sinc^2(z-m).
\]
The estimate $\tau(n)\le2\sqrt n$ gives normal convergence on
compact sets. Thus $A_c(m)=b_c(m)$ at every integer.

\begin{proposition}\label{bridgeA}
For every such $c$,
\begin{equation}\label{interp}
 A_c(z)=-\frac{\sin^2\pi z}{\pi^2}\sum_j c_j B'(z+j).
\end{equation}
At integer points the right side is filled in by continuity.
\end{proposition}
\begin{proof}
Differentiate \eqref{partials} and change index to obtain
$-B'(z+j)=\sum_{m\in\Z}\beta(m+j)/(z-m)^2$ off the integers.
Now $\sin^2\pi(z-m)=\sin^2\pi z$. At an integer $m$ the limiting
value is the coefficient $b_c(m)$ of the double pole, or zero
if that pole is absent.
\end{proof}

With $c_{-1}=c_1=1$ and all other entries zero, this is precisely the
interpolant of \Ser{14}. It turns the two translates of \Ser{5}
into a single entire function. Its value at $6$ is zero, its value
at $8$ is one, and its value at $7$ is four.

\subsection{Differential rank of interpolants}
A family is \emph{differentially algebraically independent} over
a differential field if the functions and all their derivatives,
including order zero, are algebraically independent over that field.
We use the derivation $\dd/\dd z$. Let $\calD$ denote the field
of germs differentially algebraic over $\C(z)$ in a common germ
field. It contains $\sin\pi z$ and all rational functions.

The algebraic pullback theorem of \Ser{5} states that $B(g_i)$
are differentially independent for nonconstant algebraic arguments
distinct up to sign. The assertion persists over $\calD$.
For arguments meromorphic on a connected Riemann surface and
coefficients in its meromorphic function field, the corresponding
criterion requires each argument to have a pole. The poles may be
at different points.

\begin{theorem}\label{differential}
Let $c^{(1)},\ldots,c^{(r)}$ be finitely supported complex vectors on
$\Z$. The differential transcendence degree over $\calD$ of the
differential field generated by their interpolants is
\[
 \dtr_{\calD}\calD\langle A_{c^{(1)}},\ldots,A_{c^{(r)}}\rangle
   =\dim_{\C}\Span\{c^{(1)},\ldots,c^{(r)}\}.
\]
For $c\ne0$, the translates $A_c(z+h)$ at distinct integral shifts
$h$ are jointly differentially independent, even after subtracting
a different constant from each.
\end{theorem}
\begin{proof}
Use the union of the finite supports. The functions $B'(z+j)$
and all their derivatives are a subfamily of the independent
derivatives of the $B(z+j)$. Independent rows of the coefficient
matrix extend to a basis. The resulting invertible constant change
of coordinates acts at every derivative order, preserving algebraic
independence. Multiplication by the common nonzero element
$-\sin^2(\pi z)/\pi^2$ of $\calD$ gives an invertible triangular
change at each finite jet order. These rows therefore give the lower
bound, and every remaining row is their linear combination.

The coefficient vector for the translate by $h$ corresponds to
$T^h\sum_j c_jT^j$ in $\C[T,T^{-1}]$. Multiplication by a nonzero
Laurent polynomial is injective, so distinct translates give
independent rows. Subtracting constants is invertible over $\calD$.
\end{proof}

In particular, the entire function $A_c-1/2$ of \Ser{14} has no
nonzero algebraic differential equation over $\C(z)$. Its real
zeros nevertheless have an exact description in terms of primes,
given in Section~\ref{paired}.

\subsection{Two other kinds of independence}
In \Ser{6} one keeps only ordinary pole positions. Fix one
representative of each pair $\rho,-\rho$ of nonconstant rational
functions. Starting with $F_0(z)=z$, form
$F_i=B(\rho_i(F_{i-1}))$. The set of ordinary poles of $F_k$
determines the entire word $\rho_1,\ldots,\rho_k$ up to the chosen
convention, even with finitely many erroneous or missing poles.
On the sphere the least number of successive accumulation-set
operations needed to obtain the empty set is $k+1$ for $k\ge1$.
The sign convention is essential because $B$ is odd. Points of
failure of meromorphic continuation are excluded from the ordinary
pole set.

A different representation uses the ordinary generating functions
\[
 \calL_\nu(q)=\sum_{n\ge1}\tau_\nu(n)q^n,\qquad |q|<1,
\]
where $\tau_\nu$ counts ordered products of $\nu$ positive factors,
allowing ones. The local result of \Ser{1} applies at a primitive
root $\xi$ of odd prime order $P$. All
$(q\partial_q)^j\calL_\nu(q^d)$ with $\nu\ge2$, $P\nmid d$,
$d\ge1$, $j\ge0$ are algebraically independent over meromorphic germs
in a full neighbourhood of $\xi$, testing relations on the disc side.
For a fixed finite set of dilations the excluded primes are finite.
It follows that any rational expression over $\C(q)$ depending
genuinely on these derivative variables has the unit circle as a
natural boundary for meromorphic continuation. Theorem~\ref{differential}
illustrates the distinction between this boundary conclusion and
differential independence. The interpolants there extend to all of
$\C$.

\subsection{Coefficient tests}
To move between conventions on factors, let $c_h(n)$ count ordered
products of $h$ factors greater than one. Then $c_2=\beta$ on
$\N$ and
\begin{align}
 F_h(x,s)&=\sum_{n\ge2} c_h(n)x^n n^{-s},\qquad |x|<1,\label{F}\\
 F_2(x,0)&=\calL_2(x)-\frac{2x}{1-x}+x.\notag
\end{align}
In \Ser{9} the variables are $E_x^aD_s^bF_h$, where
$E_x=x\partial_x$ and $D_s=\partial_s$. For a single $h\ge1$, take a
nonempty set of $r\le6$ distinct pairs $(a,b)$ of nonnegative
integers, containing $(a,j)$ for $0\le j\le b$ whenever it contains
$(a,b)$. Write $M$ for the $r$th integer with at least $h$ prime
factors counted with multiplicity. Among nonzero polynomial expressions
of total degree at most $d$ in these variables, the largest possible
first nonzero Dirichlet index is $M^d$. There is an optimal test
using $\binom{d+r}{r}$ coefficient positions through that index.
Coefficients are taken formally over $\C(x,s)$ or, after fixing
$0<|x|<1$, over $\C(s)$.

For a full second jet there are six variables. The first six allowed
indices for $h=2$ are $4,6,8,9,10,12$. Thus a quadratic expression
has $28$ unknown coefficients and admits $28$ test positions through
$144$. The analogous largest index for the second jet of Hilbert's
series $F_1+x$ is $49$. The joint algebraic independence of the mixed
derivatives over all $h$ in \Ser{9} is a separate assertion without
the six-variable restriction on the sharp test.

\section{Jumps, Taylor coefficients and transport}\label{boundary}

The same coefficients admit two useful summations. Summing over
multiples detects jumps. Summing over divisors gives Fourier
coefficients of a holomorphic function.

\subsection{Multiples}
For $s>1$ real and $d\ge1$ put
\[
 W_s(x)=\sum_{n\ge1}\beta(n)n^{-s}\left(\tfrac12-\{nx\}\right),
 \qquad J_d(s)=\sum_{d\mid n}\frac{\beta(n)}{n^s},
\]
where $\{x\}$ is the fractional part. The jump, right value minus
left limit, at a reduced fraction of denominator $d$ equals $J_d(s)$.
This follows by uniform convergence. The strong $p$-variation on an
interval $I$ is the supremum over partitions of
$(\sum_i |W_s(x_i)-W_s(x_{i-1})|^p)^{1/p}$. For $p\ge1$ and bounded
$I$ of positive length, \Ser{3} proves
\[
 V_p(W_s;I)<\infty\quad\Longleftrightarrow\quad ps>2 .
\]
For general coefficients of subpolynomial growth the forward
implication needs a condition preventing cancellation of the jumps.
The reverse implication holds without that condition.

Restrict \eqref{partials} to $n$ divisible by $d$, calling the result
$B_{0,d}$ as in \Ser{8}. The geometric series and M\"obius inversion
give, for $j\ge1$ and $s>1$ respectively,
\begin{equation}\label{jumps}
 [z^{2j-1}]B_{0,d}(z)=-2J_d(2j),\qquad
 \frac{\beta(n)}{n^s}=\sum_{k\ge1}\mu(k)J_{kn}(s).
\end{equation}
For the first identity expand $2z/(z^2-n^2)$ about zero. For the
second, the coefficient at $nm$ involves $\sum_{k\mid m}\mu(k)$.
The double series converges absolutely by the divisor bound
$\tau(n)=O_\eps(n^\eps)$. In particular
$B'(0)=-2(\zeta(2)-1)^2$.

\subsection{Reading a bounded integer from a normalized jump}
The value $J_d(s)$ was defined using the denominator $d$. Suppose
instead that an instrument reports just the scalar
\begin{equation}\label{profile}
 U_d(s)=d^sJ_d(s)=\sum_{k\ge1}\frac{\beta(kd)}{k^s}.
\end{equation}
For $s>2$, equation~\eqref{mass} realizes this value as a single matrix entry up to sign. For $d\ge2$ the Euler product gives
\[
 U_d(s)=\zeta(s)^2\prod_{p^e\parallel d}(e+1-e p^{-s})-2\zeta(s).
\]
Indeed, $\sum_{j\ge0}(e+j+1)t^j=(e+1-et)/(1-t)^2$.
The first example now gives
$U_6(2)-U_8(2)=\zeta(2)^2/18$, despite equality of the original
residues. The following bound applies to all integers in a finite
range.

\begin{proposition}\label{decode}
Let $D\ge2$ be an integer and
$s\ge1+(D+1)\log(8D^2)$. Given $D,s$ and a real number within
$D^{-s}/4$ of $U_d(s)$ for some $2\le d\le D$, one can recover $d$
uniquely.
\end{proposition}
\begin{proof}
Write $u$ for the given number. For $m=1,\ldots,D$ subtract the
terms already found, multiply by $m^s$ and round to the nearest
integer. The remaining tail satisfies
\begin{align*}
 m^s\sum_{k>m}\frac{\beta(kd)}{k^s}
 &\le Dm\left(\frac m{m+1}\right)^{s-1}
                    \left(1+\frac{m+1}{s-2}\right)
 \le\frac14 .
\end{align*}
The first inequality uses $\beta(kd)\le Dk$ and integral comparison.
For the second, $\log(1+1/m)\ge1/(m+1)$ and $s-2>D+1$.
The input error after scaling is at most $1/4$. The tail estimate
is strict, so each rounding recovers $\beta(md)$ exactly.
For every prime $p\le D$ the recovered numbers give
\[
 \frac{\beta(pd)+2}{\beta(d)+2}
   =\frac{\tau(pd)}{\tau(d)}=1+\frac1{v_p(d)+1}.
\]
This determines each exponent and hence $d$.
\end{proof}

One may reduce the required exponent by stopping the rounding
at $M=\lfloor\sqrt D\rfloor$. A sufficient pair of bounds is
\[
 s\ge1+(M+1)\log(8DM),\qquad
 |u-U_d(s)|\le \tfrac14 D^{-s-1}.
\]
Indeed the same tail argument through $m=M$ uses $Dm\le DM$
and gives the exponents of all primes up to $M$. Let $a$ be the
product of their recovered powers. Then $d=a$ or $d=ap$ for a
single prime $p>M$. The recovered $\tau(d)$ distinguishes the
two cases. In the second case compare the finitely many candidates
using the Euler product. The positive factor for $a$ is at least
one, with the empty product equal to one. Two different candidate
values thus differ by at least $(D-1)^{-s}-D^{-s}\ge sD^{-s-1}$,
by the mean value theorem. This exceeds twice the allowed error.

The precision condition matters. In particular the result does not
give a uniform fixed-precision decoder for arbitrary integers.

\subsection{Collisions and exceptional parameters}

At $s=2$ a pair with the same divisor orders as $6$ and $8$
behaves differently. The numbers $35=5\cdot7$ and $125=5^3$
both have residue two. Even the normalized jumps coincide, since
\[
 (2-5^{-2})(2-7^{-2})
   =\frac{49}{25}\frac{97}{49}=\frac{97}{25}=4-3\cdot5^{-2}.
\]
Multiplying both numbers by the same positive integer coprime
to $35$ gives infinitely many such pairs.

\begin{theorem}\label{collision}
Let $\mathcal E$ be the set of real $s>1$ for which two distinct
integers $d,d'\ge2$ satisfy $U_d(s)=U_{d'}(s)$. Then $\mathcal E$
is countable and dense in $(1,\infty)$, and
$\mathcal E\cap\Q=\{2,3,4,\ldots\}$. For an integer $m\ge2$
and $2\le d,d'\le D$, distinct values at $s=m$ differ by at least
$\zeta(m)^2D^{-2m}$.
\end{theorem}
\begin{proof}
Write
\[
 P_d(s)=\frac{U_d(s)+2\zeta(s)}{\zeta(s)^2}
       =\prod_{p^e\parallel d}(1+e(1-p^{-s})).
\]
This finite Dirichlet polynomial has squarefree indices. Its
constant coefficient is $\tau(d)$ and its coefficient at $p$
is $-\tau(d)v_p(d)/(1+v_p(d))$. These coefficients determine $d$.
Uniqueness of the coefficients follows by multiplying a nonzero
difference by the smallest remaining index to the power $s$
and letting $s\to\infty$. Hence each pair gives an isolated set
of zeros, proving countability.

For prime powers $2^A,3^B$ equality is equivalent to
\[
 \frac AB=\frac{1-3^{-s}}{1-2^{-s}} .
\]
The right side is positive, real analytic and nonconstant, with
limits $4/3$ and $1$ at the two ends of the interval. It therefore
takes a positive rational value on every nonempty open subinterval.
It is also rational at every integer $s\ge2$.

For the converse take $s=a/b$ in lowest terms with $b>1$.
The numbers $k^{-a/b}$ for distinct squarefree $k$ are linearly
independent over $\Q$. Indeed, in any finite rational relation
multiply by $\ell^{a/b}$ for an index $\ell$ in it and take the
normalized trace in the number field generated over $\Q$ by the
$b$th roots of all indices in the relation.
The term at $\ell$ retains its coefficient. For $k\ne\ell$ one of
$\ell/k$ and $k/\ell$, say $r$, has a prime occurring to exponent
one in its reduced numerator. Clearing denominators in $X^b-r$
gives an Eisenstein polynomial at that prime. The $b$ conjugates
of $r^{1/b}$ differ by the $b$th roots of unity, so their powers
of exponent $a$ or $-a$ sum to zero since $b\nmid a$. By transitivity of normalized
trace each other term disappears. This proves independence and
hence injectivity at $s=a/b$.

Finally $P_d(m)$ has denominator dividing
$(\prod_{p\mid d}p)^m\le D^m$. Subtraction gives the asserted
bound after multiplication by $\zeta(m)^2$.
\end{proof}

Thus one exact reading at $s=3/2$ identifies an integer uniquely.
This assertion alone gives no stable reconstruction at fixed
precision. For instance the values at primes converge to the
same limit as the primes grow.

\subsection{Two approaches to an irrational point}
For real $r>2$ and $\im w>0$ let
\[
 L_r(w)=\sum_{n\ge1}\beta(n)n^{r-1}
             \frac{\expon(nw)}{1-\expon(nw)}
        =\sum_{k\ge1}F_2(\expon(kw),1-r),\qquad
 \expon(w)=\exp(2\pi\ii w).
\]
The Fourier coefficient at $m$ is $\sum_{n\mid m}\beta(n)n^{r-1}$.
For irrational $x$ let $\mu_{\rm irr}(x)$ be the supremum of $\nu$
such that $|x-a/q|<q^{-\nu}$ for infinitely many reduced fractions.
By \Ser{4},
\begin{equation}\label{vertical}
 \limsup_{y\downarrow0}\frac{\log|L_r(x+\ii y)|}{\log(1/y)}
       =r-\frac{1}{\mu_{\rm irr}(x)} .
\end{equation}
Here $1/\infty=0$. In particular the value at any quadratic irrational
is $r-1/2$.

For the tangential problem of \Ser{15} let $s>2$. One arithmetic
system uses the residues
\[
 R_n=\begin{pmatrix}
 0&\ind_{n\equiv-3\bmod 840}&0\\
 0&-\beta(n)&\beta(n+4)\\
 0&0&-\beta(n)-\beta(n+8)
 \end{pmatrix}.
\]
At $t=a/q$ in lowest terms, $q>0$, the matrix mass in the
regularized Cauchy transform is
\begin{equation}\label{mass}
 N_t=q^{-s}\sum_{k\ge1}k^{-s}R_{ka},\qquad
 -(N_t)_{22}=q^{-s}U_{|a|}(s)\quad(a\ne0).
\end{equation}
Thus the negative of entry $(2,2)$ at the integer $d$ gives exactly
\eqref{profile}. The last diagonal entry controls a different
observation, the convergence of a whole matrix.

More precisely, set $w_t=-(N_t)_{33}$ and take the coefficient
$\calM(z)=C+\sum_{t\in\Q}N_t((z-t)^{-1}+t/(1+t^2))$, with $C$ a fixed real
upper triangular matrix, in the equation $2\pi\ii Y'=\calM(z)Y$.
Transport along $x+r\exp(\ii\theta)$ from $\theta=\epsilon$ to
$\pi-\epsilon$, where $\epsilon=\exp(-\kappa g(r))$ and $\kappa>0$.
For the two choices $g(r)=\log(1/r)$ or $g(r)=r^{-\alpha}$,
$0<\alpha<s/2$, put
\[
 L_\pm(x)=\limsup_{\substack{t\in\Q,\ t\to x\\\pm(t-x)>0}}
               w_t g(|t-x|).
\]
At irrational $x$ the matrix tends to the identity exactly when
both limsups vanish. The upper and lower limits of the continuous
phase of its last diagonal entry, fixed by the transport integral,
are $\kappa L_+/(2\pi)$ and $-\kappa L_-/(2\pi)$.
The divergence sets among irrational centres have Hausdorff
dimensions $0$ and $2\alpha/s$ for these two choices, respectively.
Both one-sided amplitudes can be prescribed independently.

\subsection{Approximation by fractional parts}
A Hilbert space version of the dilation problem is treated in
\Ser{17}. Set $\chi=\ind_{[1,\infty)}$ and $e_n(x)=\{x/n\}$ in
$L^2((0,\infty),\dd x/x^2)$. Let $p_N$ be the projection of $\chi$
onto the span of $e_1,\ldots,e_N$ and $p_N^0$ its projection onto
the span of $e_n-e_1/n$ for $2\le n\le N$. Uniformly for $M\ge N\ge3$,
including projection onto the closed spans at $M=\infty$,
\[
 \|p_M-p_N\|^2+\|p_M^0-p_N^0\|^2\ll(\log\log N)^{-2}.
\]
The limiting distance to the first closed span is zero exactly under the
Riemann hypothesis by the B\'aez-Duarte criterion discussed there.
Orthogonality gives
$\|\chi-p_N\|^2=\|\chi-p_\infty\|^2+\|p_\infty-p_N\|^2$.
The estimate controls the last term and leaves the first one open.

\section{Samples, filters and unlabelled spectra}\label{sampling}

Suppose that the coefficients of an unknown linear combination of
kernels are to be recovered up to identities among the kernels. The
cost of determining the function
depends on the unit in which we count observations.

\subsection{One residue per observation}
Write $\psi_n(z)=(z-n)^{-1}+1/n$ for $n\ne0$ and set
\[
 B_{a,q}(z)=\sum_{\substack{0\ne n\in\Z\\n\equiv a\bmod q}}
               \beta(n)\psi_n(z),\qquad
 X_d f(z)=d^{-1}f(z/d).
\]
Then $X_d\psi_n=\psi_{dn}$. Since $\psi_n(z)=O_K(n^{-2})$ on
compact sets for $|n|$ large, one can group these series by their
poles. A useful warning about sampling only at positive integers is
\begin{equation}\label{negative}
 B_{8,12}-2X_2 B_{4,6}+X_4 B_{2,3}=\psi_{-4}.
\end{equation}
Indeed the left side is a sum of $\psi_{4m}$ for $m\equiv2\bmod3$
with coefficients
$\beta(4m)-2\beta(2m)+\beta(m)$. For $|m|>1$ these vanish because
$\tau(2^k |m|)$ is affine in $k\ge0$. At $m=-1$ the coefficient is
one. The integer $1$ belongs to the other nonzero residue class.

All three terms in \eqref{negative} belong to the span of the
$108$ functions $X_d B_{a,12}$ for $d\mid36$ and $a\bmod12$.
In this space \Ser{8} obtains dimension $100$, of which positive
residues see $97$. A set of $100$ integer samples of residues can
determine the function. The smallest possible radius
$R=\max|n|$ is $1980$. Four negative points are needed for
$1980\le R<2340$, and three suffice and are necessary for $R\ge2340$.
The extra negative point at the smaller radius is a cost of limiting
the positive samples too.

\subsection{One function per observation}
Now use $\tau(|n|)$ itself and give the observer the unweighted
transform $C_1$ for free, where
\[
 C_w(z)=\sum_{n\ne0}\tau(|n|)w(n)\psi_n(z)
\]
for any $q$-periodic weight $w$. A single filter provides the
function $C_w$ as a germ. The aim is to recover all the transforms
for weights supported on single residue classes. With evaluation at
finitely many nonconstant algebraic arguments allowed, \Ser{10} gives the minimum
number of additional filters for $q>2$ in the following table.
\[
\begin{array}{c|cc}
 & \text{complex weights} & \text{weights in }\{0,1\}\\ \hline
 q\ne12 &\varphi(q)/2 &\varphi(q)/2\\
 q=12 & 2 &3
\end{array}
\]
The lower bounds allow differentially algebraic extensions. The
constructions use linear combinations, dilations and reflection.
For $q=12$ two filters with a common set of three allowed values
work exactly when the set is an image under $z\mapsto az+b$, $a\in\C^\times$, $b\in\C$, of $\{0,1,2\}$, $\{0,1,3\}$ or $\{0,1,4\}$.
Thus even the spacing between three available weights matters.
The independence theorem for primitive character twists used here
also gives a description of the differential relations among Fourier
transforms of the divisor sine series cut off at rational endpoints.

\subsection{One spectral shell per observation}
In \Ser{7} the missing information is the allocation of eigenvalues
to summands. On $X=\C/\Z[\ii]$ let a phase $\alpha$ contribute the
multiset
\[
 \Lambda_\alpha=\{|z+\alpha|^2:z\in\Z[\ii]\},
\]
in units of $4\pi^2$. For a multiset $A$ of $r$ phases the data are
the multiset union of these spectra. Each phase is considered up to
multiplication by a Gaussian unit and complex conjugation.
Poisson summation gives the dual shell data
\[
 c_A(n)=\sum_{\alpha\in A}
      \sum_{\substack{w\in\Z[\ii]\\|w|^2=n}}
      \expon(\re(w\overline{\alpha})).
\]
For $r\le4$, the shells through $2r^2$ determine $A$. Both this
cutoff and the uniform H\"older exponent $1/(4r)$ for the inverse
map in the matching metric are sharp.

The failure at five can be seen directly. Choose $x$ off all mirrors $x=\eta\bar x$ in $X$ for Gaussian units $\eta$. For $u=2+\ii$ or $2-\ii$
take all solutions of $u\alpha=x$ on $X$. Multiplication by $u$
takes the five lattice cosets making up this fibre bijectively onto
the coset of $x$. Thus
\[
 \biguplus_{u\alpha=x}\Lambda_\alpha=\tfrac15\Lambda_x.
\]
Both choices give the same result. The shortest-relation theorem
of \Ser{7} explains why this example is decisive. With
$H_\alpha(t)=\sum_{\lambda\in\Lambda_\alpha}e^{-t\lambda}$, $t>0$,
any nine distinct phase classes give linearly independent traces.
Every relation on ten distinct classes is a scalar multiple of the
difference of these two fibre sums for a point $x$ with
$x\ne\eta\bar x$ in $X$ for every Gaussian unit $\eta$.
This classifies all ambiguities at five summands.

\section{Changing the arithmetic argument}\label{powers}

\subsection{Determination of one divisor count by others}
Write $F_i=c_i\prod_a Q_a^{d_{ia}}$ for nonconstant rational
polynomials taking positive integer values at all large integers.
Use distinct primitive irreducible factors $Q_a$ with positive
leading coefficients. Form a matrix with a column for each factor
and each positive multiplicity used with that factor,
\[
            A_{i,(a,d)}=\ind_{d_{ia}=d}.
\]
Work on a nonempty stratum as in \Ser{2}, fixing the valuations
of the $Q_a(n)$ at a finite exceptional set of primes. This isolates
the scalar factors and the primes at which different factors may
meet. Away from these primes each $p$ divides at most one $Q_a(n)$.
If $p^e\parallel Q_a(n)$, its contribution to $\tau(F_i(n))$ is
$1+d_{ia}e$. Thus each column of $A$ selects a common multiplicative
factor. Rational row dependence gives determination by raising to
a common positive power and taking the unique positive root.

The converse in \Ser{2} is quantitative. A rank increase $r$ over
the observed rows permits $r$ independent target counts to run over
arbitrarily large Cartesian products of geometric progressions at
common observed values. Each point occurs infinitely often. The
observed values may depend on the size of the grid. For example,
$\tau(n)$ and $\tau(n+1)$ determine $\tau(n(n+1))$ by coprimality.
Replacing $n$ by $n^2$ in the product adds a new column, so those two
observations fail to determine $\tau(n^2(n+1))$.

\subsection{Keeping the integer and varying the power}
For $n=\prod p^{e_p}$ set $P_n(T)=\prod_{p\mid n}(1+e_pT)$.
Then $P_n(j)=\tau(n^j)$. Our opening example reads
\[
              P_6(T)-P_8(T)=(1+T)^2-(1+3T)=T(T-1).
\]
At the positive integer arguments the initial tie gives way to a
strict order. More generally, prescribe a total order with ties on
a finite set of labels at every $j\ge1$. By \Ser{12} such a sequence
can be realized by fixed integers, one per label, precisely when
the order eventually stabilizes and every pair tied in the final
order is tied at every $j$. Necessity follows from polynomiality.
The construction for sufficiency even permits pairwise coprime
integers with equal numbers of distinct prime divisors and all
ratios of their polynomials uniformly as close to one as desired
on $[0,\infty)$.

\subsection{Exact ratios and local conditions}
There is an arithmetic reason to study products of linear factors.
For primitive, pairwise nonproportional forms $L_i(n)=A_i n+B_i$
of positive integral slope, put $L=(L_i)_i$. Choose $S$ so the
forms are positive for $n>S$ and put
\[
 \Gamma_S=\langle L(n)/L(m):n,m>S\rangle\subset(\Q_{>0})^d .
\]
Operations are componentwise. Each group element is a ratio of two
products of the same length, using the same arguments in every
coordinate. At each prime dividing a slope put $I_p=\{i:p\mid A_i\}$
and let $K_p^{\rm loc}$ be the closed subgroup of
$(\Z_p^\times)^{I_p}$ generated by
\[
            (1+(A_i/B_i)z)_{i\in I_p},\qquad z\in\Z_p .
\]
By \Ser{11} this subgroup is open and a positive rational vector
belongs to $\Gamma_S$ precisely when its restrictions to $I_p$ lie
in $K_p^{\rm loc}$ for every such $p$. For each prime $p$ there are
examples on $p+1$ forms where every proper subfamily passes its test
but the full target fails.

For a finite list of distinct positive powers $j$, taking
$L_j(n)=1+jn$ turns each list of arguments into a list of prime
exponents. Assigning fresh primes to these exponents realizes the
simultaneous product ratios as $P_a(j)/P_b(j)$ for coprime $a,b$.
For translates $L_i(n)=n+h_i$ there are no local tests at all.
Section~\ref{paired} asks how far one must go in a finite interval
to realize a particular target.

\subsection{Agreement at a finite set of points}
Let $t_1,\ldots,t_b$ be distinct integers, $\ell_i\ge2$,
$L=\sum_i\ell_i$ and $k>L$. For integers $m,H$ with $H>0$ and
$m+Ht_i\ne0$, set
\[
 W(T)=(T-t_1)^{k-1-L}\prod_i(T-t_i)^{\ell_i},
 \qquad g_A(T)=m+HT+(T+A)W(T).
\]
This monic degree-$k$ polynomial agrees with $m+HT$ through order
$\ell_i-1$ at $t_i$. By \Ser{16} it is irreducible for all sufficiently
large positive integers $A$. For $\Omega=\C\setminus\Z$ every
relative path class in $\Omega$ can be represented by the image of
a path in $g_A^{-1}(\Omega)$ between any prescribed unramified
preimages of its endpoints. One may change the representative
within the class.

Now take $H=1$, include the node zero, and let $m>1$. Fix finitely
many such maps $g$, a positive integer $M$ and finitely many integral
shifts $j$ with $m+j>1$. For $t=Mn$ the inequalities
\[
 |\beta(B_*)-\beta(m+t+j)|>(\log X)^{\log 2-\eps},
 \qquad B_*\in\{g(t)+j,g(t+j)\}
\]
hold simultaneously for a proportion tending to one of $1\le n\le X$
for every fixed $\eps>0$. Thus agreement of jets and the freedom to
realize paths coexist with a quantitative discrepancy of residues.

\section{Arithmetic information from moving the base point}\label{monodromy}

A simple pole of a differential system gives a matrix that records
the effect of following a loop around the pole. We use two systems.
In the first the eigenvalues suffice for a primality test. In the
second all eigenvalues are one, and the ranks of combinations made
at several base points carry the information.

\subsection{Two neighbours of the centre}
Take the shift one and period $\operatorname{lcm}(1,\ldots,8)=840$
in \Ser{6}. Put $D(z)=(\pi/840)\cot(\pi(z-1)/840)$ and consider
\begin{equation}\label{pairODE}
 2\pi\ii Y'=
 \begin{pmatrix}
 0&D(z)&0\\
 0&-B(z-1)&B(z)\\
 0&0&-B(z-1)-B(z+1)
 \end{pmatrix}Y .
\end{equation}
At an integer $m\ge3$ the residue $R$ of the displayed matrix has
diagonal $0,-\beta(m-1),-\beta(m-1)-\beta(m+1)$ and upper entries
$R_{12}=\ind_{m\equiv1\bmod840}$, $R_{23}=\beta(m)$, $R_{13}=0$.
Positive local monodromy is conjugate to $\exp R$. Indeed the
differences of eigenvalues of $R/(2\pi\ii)$ are purely imaginary,
so the recursion for a local holomorphic change of frame is
invertible at every positive integer order.

All three eigenvalues of $\exp R$ equal one exactly when $m-1$ and
$m+1$ are prime. In that case $m$ is even and at least four.
Thus $R_{12}=0$ and $R_{23}>0$, giving one Jordan block of size two
and one of size one, both at eigenvalue one.

\subsection{The order on the divisors}
In Papers~\cite{p13,p20} take the constant basis $u_2,\ldots,u_m$
and its dual, and consider
\[
 2\pi\ii Z'=\sum_{e=2}^m K_e(z)X_e Z,\qquad
 X_e=\left(\sum_{\substack{f\mid e\\1<f<e}}u_f\right)u_e^* .
\]
At $m$ the residue on the right is $\sum_{1<e<m,\,e\mid m}X_e$.
At $6$ it is $X_2+X_3=0$. At $8$ it is $X_2+X_4=u_2u_4^*$.
One loop therefore distinguishes these two centres. When the orders
on the two sets of divisors are isomorphic, one needs a finer test.

Write $I+N_m(y)$ for transport around
$z=m+my\exp(\ii\theta)$, $0\le\theta\le2\pi$.
For $m,m'$ use the same displacements $0<|y_i|<1/\max(m,m')$.
In the constant frame at $m$ write $N_i=N_m(y_i)$ and form
\begin{equation}\label{test}
 T_m(c,b)=\sum_{i=1}^k c_iN_i+\sum_{i<j}b_{ij}[N_i,N_j],
 \qquad [U,V]=UV-VU .
\end{equation}
The least $k$ in question permits different ranks of $T_m,T_{m'}$
for generic tuples of displacements. The coefficients can be chosen
after the tuple is known and must be the same at both centres.
A common change of frame at one centre preserves all these ranks.
Independently conjugating the individual matrices can destroy the
information.

Here generic means outside a proper complex analytic subset
of the parameter domain. For two distinct odd squarefree centres
with $r\ge7$ prime factors each, two generic points never suffice. By \Ser{13}, three
suffice precisely when
\begin{equation}\label{boolean}
      \binom rj=\binom{r+1}{j-1},\qquad 3\le j\le(r-1)/2
\end{equation}
for some integer $j$. In the Boolean lattice of subsets the level
sizes are $h_j=\binom rj$. The block responsible for a rank drop
has dimensions $h_j-h_{j-1}$ and $h_{j-2}$. Equality is exactly
\eqref{boolean} by Pascal's rule. The first case is $r=14$, $j=6$.
Here $3003-2002=1001$ and each centre has $1001$ exceptional
directions on the same projective line. The two sets are disjoint,
which makes a common choice separating the ranks possible.

For $m=p^a q^b$, $m'=p^b q^a$ with distinct odd primes $p,q$,
$a>b\ge1$ and $a+b\ge5$, the divisor lattice is a product of two
chains. By \Ser{20} the least number of base points is
\[
 k=\begin{cases}
 \max(5,b+2),&a=b+1,\\
 3+\max(1,\lceil(b-1)/2\rceil),&a\ge b+2.
 \end{cases}
\]
A single commutator of two linear combinations of the $N_i$ attains
the bound, with each vector of coefficients summing to zero.
The ranks can be taken to be $\rho-1,\rho$ with
$\rho=a(b+1)-4-\min(3,b+1)$. Only the plane of the two vectors
matters for rank. At the threshold, \Ser{20} shows that the set
of separating planes in this zero-sum space is either finite or
one-dimensional. For $b=1$ and $p,q\ge5$ it consists of exactly
two planes, one for each ordering of the ranks.
The lower bound allows every test in \eqref{test}.
With $a+b=9$, the exponents $(5,4)$ require six points and $(6,3)$
require four. With $(13,12)$ the answer is fourteen. Thus the
number of base points required by this test is unbounded even with
only two underlying primes.

\subsection{Four points and linear combinations}

When \eqref{boolean} fails, consider a fourth point. First
keep only the linear part of \eqref{test}. There is an exact
answer in terms of the prime $3$.

\begin{proposition}\label{fourlinear}
Let $m,m'$ be distinct odd squarefree integers with the same number
$r\ge7$ of prime factors. At four generic displacements a common
linear combination of the $N_i$ separates the ranks if and only if
exactly one centre is divisible by $3$. In this case the separating
coefficients form one projective point, and the rank difference
is one. If \eqref{boolean} fails, four points are then optimal
even for the full test \eqref{test}.
\end{proposition}
\begin{proof}
Write $w_f=\sum_{1<e<f,\,e\mid f}u_e$ and
$J=\Span\{w_f:1<f<m,\ f\mid m\}$. We recall two facts from
\Ser{13}. The germ $N=N_m(y)$ has image $J$, whose dimension
depends only on $r$, and satisfies
\[
 2\pi\ii N'=[mL_m(m+my),N],\qquad
 L_m(z)=\sum_{e=2}^m K_e(z)X_e .
\]
The expansion in strict divisor chains shows that $Nu_e$ lies
in the span of the $w_f$ for proper divisors $f$ of $m$ dividing
$e$. At zero, $N(0)=\exp(\sum_{1<f<m,\,f\mid m}X_f)-I$.

First take a composite proper divisor $f$ with $d=m/f\ge5$.
Use columns $jf$ for $j=1,2,4,a$, where $a$ is any prime dividing
$d-2$. These multipliers are distinct, below $d$ and coprime to it.
Modulo the span of $w_b$ for proper divisors $b$ of $f$, the
columns are $F_j(y)w_f$ with $F_1=1$. A maximal proper divisor
of $f$ witnesses that $w_f$ survives in this quotient. Applying
the derivative formula to each column gives
\[
 2\pi\ii F_j'=-mK_{jf}(m+my)
          \sum_{\substack{h\mid j\\h<j}}F_h,\qquad j=2,4,a .
\]
Indeed left multiplication lowers the divisor index. On the
right, only multiples of $f$ among the proper divisors of $jf$
contribute to the indicated coefficient.

Write $z=m+my$. The single-valued derivatives $F_2',F_a'$ are
independent by their respective exclusive poles at $z=4f,a^2f$.
A positive loop around $4f$ adds $-1$ to $F_2$, by the unit residue
of $K_{2f}$ there. It therefore adds $mK_{4f}(z)/(2\pi\ii)$ to
$F_4'$, a nonzero germ even though $K_{4f}$ is regular at $4f$.
Differentiating any linear relation and continuing around this loop
first eliminates the $F_4$ coefficient. Independence of $F_2',F_a'$
then proves independence of $1,F_2,F_4,F_a$. Their evaluation vectors at four generic
points form a basis. Processing $f$ in increasing order gives
all four copies of each such $w_f$ in the image of
$x\mapsto (N_i x)_{i=1}^4$. This fills $J^4$ if $3\nmid m$.

When $3\mid m$, only $f=m/3$ remains. For distinct primes $q,t$
dividing $m/3$, the functional
\[
 \ell=\tfrac12(u_{m/(3q)}^*+u_{m/(3t)}^*-u_{m/(qt)}^*)
\]
takes value one on $w_f$ and zero on the other generators, by
direct divisibility. The preceding columns fill $(\ker(\ell|_J))^4$.
The row $\ell N$ is supported on $f,2f,m$, with entries
$1,F_2,F_3$. The same derivative calculation gives
$2\pi\ii F_j'=-3K_j(3+3y)$ and $F_j(0)=0$ for $j=2,3$.
In particular these three germs are independent and identical for
every such centre. Their four evaluation rows therefore have
a unique linear relation up to scale. Every nonzero coefficient
vector gives rank $\dim J$ except this direction, which gives
$\dim J-1$. This proves the criterion. The last assertion uses
the three-point theorem of \Ser{13}.
\end{proof}

\section{Five ways to count the same prime pairs}\label{paired}

This section uses the same endpoints for the results of
Papers~\cite{p6,p14,p18,p19}. In particular a prime at one of the
cutoffs will have the same status in every count.

\subsection{A finite version of simultaneous products}
For $\varnothing\ne H\subseteq\{0,2,6,8\}$ and $2\le j\le N$ let
\[
 A_j=(v_p(j+h))_{h\in H,\,p\le N+h},\qquad
 \Gamma_H[2,N]=\sum_{j=3}^N\Z(A_j-A_2),\qquad
 R_H(N)=\rank_\Z\Gamma_H[2,N],
\]
where $p$ runs over primes. Positive and negative coefficients of
a combination of rows of total coefficient zero give the two lists
of equal length in Section~\ref{powers}.

Put $S_j=\{h\in H:j+h\text{ is prime},\ 2j+h>N\}$.
For $h\in S_j$, the coordinate $(h,j+h)$ is supported at the single
row $j$, since its next multiple would occur at $2j+h$. All such
coordinates arising from the same $j$ must agree in every lattice
element. By \Ser{18} these equalities describe the entire integer
lattice for $N\ge64$, and already for $N\ge12$ if $H\subseteq\{0,2\}$.
Consequently
\begin{equation}\label{rank}
 R_H(N)=\sum_{h\in H}\pi(N+h)-\sum_{j=2}^N(|S_j|-1)_+ ,
 \qquad x_+=\max(x,0).
\end{equation}
For all four shifts the rank formula already holds at $N=56$
and thereafter. The integral statement is stronger. Throughout
$56\le N\le63$ the quotient of the lattice defined by the
coordinate equalities by the actual lattice is cyclic of order
$24$, by \Ser{18}.

\begin{corollary}\label{endpoint}
For any prime $p$ let $Y(p)$ be the least integer $Y$ for which
there exist equally long lists $u_i,v_i$ in $[2,Y]\cap\Z$ satisfying
\[
 \prod_i u_i=p\prod_i v_i,\qquad
 \prod_i(u_i+2)=\prod_i(v_i+2).
\]
Then
\[
 Y(p)=\max\{12,\ p(1+\ind_{\{p+2\ {\rm prime}\}})\}.
\]
\end{corollary}
\begin{proof}
The target is the unit vector at $(0,p)$, so $Y\ge p$.
To see why $Y\ge12$ is also necessary, take completely additive
functions $f,g$ with prime values
\[
\begin{array}{c|rrrrrr}
 \ell&2&3&5&7&11&13\\ \hline
 f(\ell)&2&3&5&6&11&0\\
 g(\ell)&3&5&7&9&10&15
\end{array}
\]
and set their other prime values to zero. Direct substitution gives
$g(j+2)-f(j)=4$ for $2\le j\le11$. Taking differences of the
sums over two lists in this range forces $f(p)=0$, impossible
for $p\le11$. For $Y\ge\max(12,p)$ the coordinate $(0,p)$
is tied to $(2,p+2)$ precisely when $p+2$ is prime and $Y<2p$.
The integral assertion above gives sufficiency as soon as this
tie is absent.
\end{proof}

Here are two explicit witnesses. Write $[j]$ for the formal
generator at $j$. The coefficient of $[j]$ gives the signed
multiplicity of $j$, positive for the numerator and negative for
the denominator. Then
\begin{align*}
 D_{13}={}&7[4]+8[5]+12[6]+3[8]+[13]\\
           &\quad-11[2]-4[3]-8[10]-8[12],\\
 D_{17}={}&2[5]+6[6]+3[8]+[10]+3[11]+[12]+[34]\\
           &\quad-9[2]-3[24]-[25]-[30]-3[33].
\end{align*}
For each $D_p=\sum d_j[j]$ we have $\sum d_j=0$,
$\prod j^{d_j}=p$ and $\prod(j+2)^{d_j}=1$, as one verifies by
factoring the entries. The first example uses lists of length $31$
and the second uses length $17$. It is the largest entry, $13$ or
$34$, that the corollary minimizes.

\subsection{Matching endpoints}
For an integer $X\ge24$ fix the centres and the smaller endpoints by
\[
 \calI_X=\{m\in\Z:X/2<m<X\},\qquad
 N=X-2,\quad a=\lfloor N/2\rfloor,\qquad t=m-1 .
\]
Thus $a<t\le N$. Let $T_X$ be the number of these $m$ for which
$m-1,m+1$ are prime, and write $\Delta f=f(N)-f(a)$. Write
$\pi_2(u)=\#\{p\le u:p,p+2\text{ prime}\}$.
We need the following quantities.
\begin{itemize}
\item Let $E_2(u)$ count $2\le t\le u$ at which exactly one of
$B(z)$ and $B(z+2)$ has a pole. Write $\pi^{+2}(u)=\pi(u+2)$.
\item Let $J_X$ count $m\in\calI_X$ whose positive local monodromy has Jordan form
$J_2(1)\oplus J_1(1)$ in \eqref{pairODE}.
\item In \eqref{interp} choose $c_{-1}=c_1=1$, all other entries
zero, and set $\Phi=A_c-1/2$. Let $Z_X$ count real zeros of $\Phi$
in the union of the intervals $|x-m|<1/2$, $m\in\calI_X$.
\item With $\mu$ the M\"obius function put
\[
 \calB_X=\{n\in\N:n-1\in\calI_X,\ n\equiv1\bmod6,\
               \mu^2(n)=1,\ n-2\text{ prime}\}.
\]
For $\ell=1,2$ define
\[
 W_\ell(n)=\sum_{d\mid n}\mu(d)
          \left(1-\frac{2\log d}{\log n}\right)_+^\ell,\quad
 S_\ell(X)=\sum_{n\in\calB_X}W_\ell(n),\quad
 C_\ell(X)=\sum_{\substack{n\in\calB_X\\n\ {\rm composite}}}W_\ell(n).
\]
\end{itemize}

\begin{proposition}\label{same}
For these conventions and $\ell=1,2$,
\begin{align}
 T_X=\Delta\pi_2
    &=\tfrac12(\Delta\pi+\Delta\pi^{+2}-\Delta E_2)
             =J_X=\tfrac12 Z_X\label{counts}\\
    &= R_{\{0\}}(N)+R_{\{2\}}(N)-R_{\{0,2\}}(N)
             = S_\ell(X)-C_\ell(X).\notag
\end{align}
\end{proposition}
\begin{proof}
The exclusive alternative for the two poles is also the exclusive
alternative for primality of $t,t+2$. Its indicator is the sum of
the two prime indicators minus twice their product. This gives the
first formula of \Ser{6}. The monodromy assertion follows from
Section~\ref{monodromy}. The real-cell result of \Ser{14} gives
two simple real zeros in a cell when $\beta(m-1)+\beta(m+1)=0$
and none otherwise, since every centre here is at least $12$.

In \eqref{rank} a loss for two shifts occurs precisely when both
$t,t+2$ are prime and $2t>N$. This is exactly $a<t\le N$ among
the rows. Finally a prime pair in the indicated range has larger
member $n\equiv1\bmod6$. Every prime in $\calB_X$ is such a larger
member and contributes one to both weights. Removing the composite
terms gives the last equality.
\end{proof}

\subsection{Why real zeros occur in pairs}
Here is a short proof of the real assertion used from \Ser{14},
with a location estimate in terms of the curvature at the centre.
Put $s_j=\beta(j-1)+\beta(j+1)$ and $x=m+t$ with $|t|\le1/2$.
At odd centres $m\ge13$ both neighbours are even and at least $12$,
so $s_m\ge4$. The central summand of $A_c$ alone is at least
$16/\pi^2$. At even centres $m\ge14$ both $s_{m-1}$ and $s_{m+1}$
are at least four. If $1/3\le|t|\le1/2$, the nearer neighbour
therefore contributes at least
\[
              \frac{4\cdot(3/4)}{\pi^2(2/3)^2}>\frac12.
\]
If $|t|\le1/3$ and $s_m\ge1$, the central contribution is at least
$\sinc^2(1/3)>1/2$. These estimates also hold at $m=12$ by
inspection of $s_{11}$ and $s_{13}$.

It remains to consider $s_m=0$ on $0<t\le1/3$. For every nonzero
summand at offset $k\ne0$ the logarithmic derivative is
\[
        2\left(\pi\cot(\pi t)+\frac1{k-t}\right)
                  \ge 2(\pi/\sqrt3-1)>0 .
\]
Termwise differentiation is justified by normal convergence.
For $t=-u$ with $0<u\le1/3$, replace $k$ by $-k$ in the sum.
The same estimate in $u$ applies with coefficients $s_{m-k}$, so
the derivative in $t$ is negative on the left. Since
$\Phi(m)=-1/2$, there is one simple root on each side.

For such a centre put
$H_2(m)=\sum_{k\ne0}s_{m+k}/k^2=A_c''(m)/2$. Factoring
$t^2\sinc^2 t$ out of the series and using
$1-|t|\le|1-t/k|\le1+|t|$ at either root gives
\[
 1-|t|\ \le\ \sqrt{2H_2(m)}\,|t|\
              \le\ \frac{1+|t|}{\sinc t}.
\]
In particular the two real zeros are
$m\pm A_c''(m)^{-1/2}+O(A_c''(m)^{-1})$ with an absolute implied
constant. This relates their separation to the same kernel
derivatives that occur in \eqref{interp}.

\subsection{A check with a prime pair at the boundary}
Take $X=61$. Then $N=59$, $a=29$. The pair $(29,31)$ is excluded
and $(59,61)$ is included. The two rows below use the smaller
endpoint $t$ as a common horizontal coordinate.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(387,60)
\put(48,50){\makebox(0,0)[r]{\small $t$ prime}}
\put(48,26){\makebox(0,0)[r]{\small $t+2$ prime}}
{\color{black!30}
\put(55,50){\line(1,0){319}}
\put(55,26){\line(1,0){319}}
\multiput(55,48)(11,0){30}{\line(0,1){4}}
\multiput(55,24)(11,0){30}{\line(0,1){4}}}
\put(176,26){\color{accent}\linethickness{1.2pt}\line(0,1){24}}
\put(374,26){\color{accent}\linethickness{1.2pt}\line(0,1){24}}
\put(66,50){\circle*{5}}
\put(132,50){\circle*{5}}
\put(176,50){\circle*{5}}
\put(198,50){\circle*{5}}
\put(242,50){\circle*{5}}
\put(308,50){\circle*{5}}
\put(374,50){\circle*{5}}
\put(110,26){\circle*{5}}
\put(154,26){\circle*{5}}
\put(176,26){\circle*{5}}
\put(220,26){\circle*{5}}
\put(286,26){\circle*{5}}
\put(352,26){\circle*{5}}
\put(374,26){\circle*{5}}
\put(66,11){\makebox(0,0){\scriptsize 31}}
\put(110,11){\makebox(0,0){\scriptsize 35}}
\put(132,11){\makebox(0,0){\scriptsize 37}}
\put(154,11){\makebox(0,0){\scriptsize 39}}
\put(176,11){\makebox(0,0){\scriptsize \color{accent}\bfseries 41}}
\put(198,11){\makebox(0,0){\scriptsize 43}}
\put(220,11){\makebox(0,0){\scriptsize 45}}
\put(242,11){\makebox(0,0){\scriptsize 47}}
\put(286,11){\makebox(0,0){\scriptsize 51}}
\put(308,11){\makebox(0,0){\scriptsize 53}}
\put(352,11){\makebox(0,0){\scriptsize 57}}
\put(374,11){\makebox(0,0){\scriptsize \color{accent}\bfseries 59}}
\end{picture}
\end{center}
There are seven dots in each row. Ten positions have just one dot,
since $E_2(59)=19$ and $E_2(29)=9$. Thus the first expression in
\eqref{counts} gives $(7+7-10)/2=2$. The vertical segments at
$41,59$ give the centres $42,60$ for the two monodromies and the
four real zeros. The three ranks give $17+18-33=2$.
Finally $\calB_{61}=\{43,55,61\}$. Since $55=5\cdot11$, the
composite term in the first weight is $2\log 5/\log 55$.
It contributes to the weighted total even in this small example.

\subsection{Estimates sufficient for infinitude}
For the scale of the weighted sums write
\[
 C_{\rm twin}=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),\qquad
 H_X=2C_{\rm twin}\int_{X/2}^X
           \frac{\dd t}{\log(t-1)\log(t+1)} .
\]
The estimates of \Ser{19} at the square-root cutoff, with
$L=\log X$ and $0<\sigma<3/2-\sqrt2$, give
\begin{align*}
 S_1(X)&=2H_X+O_\sigma(H_X L^{-\sigma}),\\
 S_2(X)&=4H_X-c H_X/L+O_\sigma(H_X L^{-1-\sigma}),
\end{align*}
where, writing $\gamma_E$ for Euler's constant,
\[
 c=8\left(\gamma_E+\log2+\tfrac12\log3
       -\sum_{p\ge5}\frac{\log p}{p(p-1)(p-2)}\right)>0.
\]
Indeed the integral for the secondary term in \Ser{19} has
one extra factor $1/\log(t+1)=L^{-1}+O(L^{-2})$ compared with
the integral in $H_X$. This gives the displayed form with a
further error $O(H_X/L^2)$.
For example, an upper bound $C_1(X)\le(2-\delta)H_X$ with fixed
$\delta>0$ along an unbounded sequence would imply
$T_X\ge\delta H_X/2$ there for large $X$. The two displayed
estimates alone leave $C_1,C_2$ undetermined. Subtracting them
eliminates the prime term exactly, since $S_2-S_1=C_2-C_1$.
Indeed \Ser{19} proves that for some $\delta_0,c_0>0$ at least
$c_0H_X$ composite members of $\calB_X$ have all prime factors
above $X^{\delta_0}$ and $W_2-W_1\ge c_0$. Removing small
prime factors alone therefore leaves a substantial contribution.

The nonreal zeros illustrate a related distinction. For integers
$Y\le m\le2Y$ and fixed real $v$, count cells $|\re z-m|<1/2$
containing a zero of $\Phi$ with $0<\im z<y_Y(v)$, where
\[
 y_Y(v)=(\log Y)^{-\gamma}
      \exp\!\left(\frac{v\log 2}{2}\sqrt{\log\log Y}\right),
 \qquad \gamma=\sqrt2-1-\tfrac12\log2.
\]
By \Ser{14} the proportion tends to $G(v)^2$, with $G$ the standard
normal distribution function. At $v=0$ the limit is $1/4$.
This count concerns nonreal zeros. In particular a cell with no
nonreal zero in the strip need not contain a real zero. The limit
does not furnish a lower bound for $Z_X$.

\section{Components and radial regularity at prime-pair centres}\label{components}

\subsection{One component for each prime pair}
The two real zeros in a prime-pair cell have a counterpart in a mapping problem.
Keep the same neighbour sum $B(z-1)+B(z+1)$ and put
\[
 \Psi(z)=\frac{\pi}{6}\cot\frac{\pi z}{6}-\frac1z-B(z-1)-B(z+1).
\]
At a positive multiple $m$ of six the residue is
$1-\beta(m-1)-\beta(m+1)$. It is positive precisely when both
neighbours are prime. Paper~\cite{p26} proves that the components of
$\{\im z>0,\ \im\Psi(z)<0\}$ correspond exactly to these centres and
their negatives. Each lies in $|z-m|<1/2$ and maps conformally onto
the lower half-plane. Thus for any fixed $\im w<0$, counting the
solutions of $\Psi(z)=w$ in the upper half-discs at the centres in
$\calI_X$ gives $T_X$.

\subsection{A telescoping test for the set of centres}
One can also sum over the positive centres $m\ge6$ themselves. For
$A\subseteq\N$ and an integer $b\ge2$ put
\[
 D_A(s)=\sum_{m\in A}(\e^{-ms}-\e^{-bms}),\qquad s>0.
\]
On a progression $m=cb^j$, $j\ge0$, the sum telescopes to
$\e^{-cs}$. The converse in \cite{p27} uses only the expansion
$D_A(s)=k+as+o(s^2\log(1/s))$ as $s\downarrow0$ for some real
$k,a$. Such an expansion forces $k$ to be a nonnegative integer
and holds exactly for sets differing in finitely many places from
a union of $k$ disjoint such progressions. The empty union corresponds
to $k=0$. For $k>0$ each progression retains a full tail after
finitely many changes. For $b=2$ the set of positive centres above
contains no complete progression. Indeed, if $m$ is a centre
and $p=m-1$, then $2^{p-1}m-1$ is a larger multiple of $p$.
The expansion for this set is therefore equivalent to its finiteness.

\section{Coefficients, products and prescribed prime factors}\label{newalgebra}

The coefficient tests in Section~\ref{analytic} have two extensions.
One asks whether a relation can hold near a boundary point. The
other asks how many coefficients suffice to detect a relation in a
fixed space. For the product problem of Section~\ref{paired}, the
corresponding finite question is how large a power of a given
target is needed to reach the lattice.

\subsection{Coefficients and radial limits}
Write $Z_{w+1}(q)=\sum_{a,b\ge1}a^wq^{ab}$ for $|q|<1$ and
$D=q\partial_q$. Thus $Z_1=\calL_2$. At every point of the unit
circle, $Z_2,Z_4,Z_6$ together with all $D^jZ_{2a+1}$, $a,j\ge0$,
are algebraically independent over the meromorphic germs there
\cite{p21}. For $q=\lambda\exp(-4\pi^2z/c^2)$ with $\lambda$ of
order $c$, the leading term of a nonzero polynomial in this family
has the form $\e^{-m/z}z^\ell A(\log z)$ as $z\downarrow0$.
The exponential order $m$ vanishes for the odd indices alone.

In the higher divisor series of \cite{p1} give factor $n_i$ the
weight $\chi_i(n_i)n_i^{w_i}$. Take at least two factors,
primitive Dirichlet characters, nonnegative integral weights with
minimum zero and a common sign $\chi_i(-1)(-1)^{w_i}$ within each
product. Paper~\cite{p24} gives the same local independence at every
boundary point for distinct triples of factor multiset, positive
integral dilation and Euler derivative order.

For additive twists there are already linear relations, for instance
$Z_1(q)+Z_1(-q)=4Z_1(q^2)-2Z_1(q^4)$ by counting even products.
Fix a nonempty finite $I\subset\Z_{\ge0}^2$. For $(w,j)\in I$
take the complex
span of $D^j[Z_{w+1}(\lambda q^d)]$ for $d\,\ord(\lambda)^2\mid M$,
where $\lambda$ is a root of unity. By \cite{p23} the shortest
determining coefficient prefix has length $B_I(M)$ with
$B_I(M)/M$ depending only on $\gcd(M,L)$ for an integer $L$ fixed
by $I$. At level two, $I=\{0,2,4,6\}\times\{0,1,2,3\}$
gives dimension $32$ and prefix length $33$.

In the Bachmann--K\"uhn algebra of multiple $q$-zeta values, give
$D^rZ_s$ weight $s+2r$. Modulo lower weight and lower depth, the
products $(D^rZ_{2j+1})(D^aZ_{2b})$ with $j,r,a\ge0$, $b\ge1$
and $j+r+a+b=m$ form a rational basis in weight $2m+1$ and depth
two \cite{p30}. Its dimension is $\binom{m+2}{3}$ for $m\ge1$.

For the rational-weight Vafa--Witten numerators of the projective
plane in the slope-stack convention, Paper~\cite{p35} assumes the
blow-up and ordered stack identities
in ranks one through four. Under these hypotheses the three distinct
rank-four components at a finite set $S$ of positive rational scales
contribute differential transcendence degree $3|S|$ over the
differential field generated over $\C(q)$ by all positive rational
dilations of $\eta$, the $A_2$ theta series and the rank-two and
rank-three numerators.

\subsection{Powers of a target and prescribed prime factors}
For the product problem of \cite{p18}, the order of a target in
the quotient of the valuation lattice by the row differences is
the least positive exponent making the target representable,
or infinity if no such exponent exists.
For shifts $0,96$ and entries in $[2,Y]$, the square of $(2,1)$
first occurs at $Y=32$, since
\[
 \left(\frac{16^2}{2\cdot32},\frac{112^2}{98\cdot128}\right)=(4,1).
\]
Indeed $v_2(n+96)-v_2(n)$ vanishes for $2\le n<64$ except at
$32$, where it is two. The target itself first occurs at $64$.
By varying the scale of $\{0,1,2,4\}$ one can obtain any prescribed
finite abelian group as a direct summand of the quotient \cite{p22}.

Paper~\cite{p25} counts all elementary divisors together. Fix a lower endpoint $K\ge2$ for the rows $K\le n\le Y$ and take
$k\ge4$ distinct nonnegative shifts divisible by $\operatorname{lcm}(1,\ldots,k)$
and dilate them by a uniform integer in $[1,c\sqrt Y]$ for sufficiently
small fixed $c>0$. After multiplication by $12(\log Y)^4/Y$, the
vector of torsion multiplicities converges in law. Its limit is a
product of a vector taking finitely many values and an independent
scalar Euler product. The large primes thus supply a common factor
for every coordinate.

A different use of shifted factors prescribes the largest prime
factor $q$ of a positive squarefree twist parameter $d$ \cite{p34}.
Fix an elliptic curve over $\Q$ with full rational two-torsion and
$0<\eps<1$. Uniformly for $H^\eps\le q\le cH$, the number of
$d\le H^4$ with this largest prime factor and a nontorsion rational
point of canonical height at most $(\log d)/8+C$ on the twist is
$\asymp H^2/q$, for suitable $c,C>0$. The construction puts $q$
in the common difference of an arithmetic progression.

\section{Divisor phases and traces of loops}\label{newloops}

Section~\ref{monodromy} compared the ranks of local matrices at
different points. Here we keep the base point fixed and vary the
loop. Scalar phases record windings. A matrix representation can
also record the order in which the loop visits the punctures.

\subsection{Winding numbers and projections}
For composite $m$ replace each ordered factorization by a phase and
average over the $\beta(m)$ choices,
\[
 F_m(t)=\frac1{\beta(m)}
        \sum_{\substack{de=m\\d,e\ge2}}(d/e)^{\ii t}.
\]
For instance $F_{56}=F_{16}F_{14}$ and $F_{104}=F_{16}F_{26}$.
Hence $F_{56}/F_{14}$ and $F_{104}/F_{26}$ have equal windings
along any common loop avoiding the zeros. For a finite set of centres,
the shared factors give a bipartite multigraph. Choose a reference edge $o$ and write
$w_m$ for the winding of $F_m/F_o$ along a common loop avoiding
the zeros in $|\im t|<1$. All integer assignments with $w_o=0$
and alternating sum zero around every cycle occur, and these are
the only ones \cite{p28}. Two parallel edges form a cycle of length two.

For Gaussian integers the norms $Q^2+d^2$ supply related sums
$\sum_{a\mid Q^2+d^2,\ 1<a<Q^2+d^2}a^{\ii t}$. As the prime $Q$
ranges uniformly over a dyadic interval in a fixed reduced residue
class, the joint limit for finitely many distinct positive $d$ has
product support on $\re t>0$, $0<\im t<1$. Each coordinate can be
any holomorphic function omitting $-1$ or the constant $-1$.
For the infinite family of Gaussian divisor phases on a vertical
line constructed in \cite{p32}, every relative neighbourhood in
the common nonzero set in $|\im t|<1$ admits a sequence of ratios
with arbitrary simultaneous integer windings. No covering makes
all the ratios to a fixed reference admit continuous square roots.

The same $F_m$ also weight the rows $(1,m,\ldots,m^{r-1})$ in
\cite{p33}. Orthogonal projection onto the complement of the column
space defines a connection. For $n>2r$ distinct composite labels
its trace-free part is Yang--Mills for some positive area form on
some regular disc exactly when all but at most one label are prime
squares. These squares are precisely the labels with $F_m\equiv1$.

\subsection{Four traces of a based loop}
For two meridians $P,Q$ about distinct punctures the words
$PQ,QP$ have the same winding numbers and the same trace.
In the rank-two systems of \cite{p29} with faithful monodromy,
the four traces along $wR$ for $R=1,P,Q,PQ$ distinguish all
based classes $w$, and no three fixed references suffice.
On the punctured Gaussian lattice one can fix the upper entry
from divisor counts and obtain faithfulness almost surely by
a random entire perturbation of the lower entry.
Paper~\cite{p31} restricts the latter to $t\,\dd(x^4)$ and proves
faithfulness outside an at most countable set of $t$. Choose $P,Q$ to be positive based meridians about $0,1$.
For a fixed finite list of loops and their inverses, the exact Taylor coefficients
of the four traces at zero through degree $O(n^{5/3})$ distinguish
all based classes represented by words of length at most $n$.

\section{The scale and duration of an observation}\label{window}

The choice of observations affects three distinct quantities below.
Adding a dilation changes an approximation error. Extending the
observation time changes the probability of seeing a configuration.
Shrinking a disc changes the arithmetic patterns detected by a zero.

\subsection{Integer and real dilations}
In the fractional part problem of \cite{p17} let
$d_N=\|\chi-p_N\|$ and let $\delta_N$ be the distance obtained
by allowing every real scale in $[1,N]$. Integer scales give affine
functions on $[1,2)$, whereas $\{2x/3\}$ jumps at $3/2$.
For $N=2$, adding the single scale $3/2$ to $1,2$ and reoptimizing
reduces the squared error from about $0.289965$ to $0.248416$,
a reduction of $14.33\%$. Paper~\cite{p36} proves unconditionally that
$\liminf_{N\to\infty}(\log N)^2(d_N^2-\delta_N^2)>0.088$.
The unscaled gap tends to zero exactly under the Riemann hypothesis.

\subsection{Events missed by a single snapshot}
Consider the $100$ fast pairs in the matching example of \Ser{37}.
The probability of seeing one or more of them at a fixed time is about
$0.985\%$. During a unit interval the probability lies between
$46.65\%$ and $47.33\%$. A single individual can take
part in many successive encounters. In \cite{p37} the edges of a
finite $k$-partite $k$-uniform hypergraph, $k\ge2$, specify
the types needed for an encounter. The count sums, over the edges,
the product of the population sizes of their types. For stationary
dynamics with single births and deaths, let $\nu_x$ be reference
masses and $r_x$ rates. Assume the birth and individual death
rates are comparable to $r_x\nu_x$ and $r_x$, respectively, uniformly
over all states. Assign
nonnegative weights to edges, bounding their sum over edges containing
each nonempty $u$ by
$(\prod_{x\in u}\nu_x)(1+T\sum_{x\in u}r_x)$.
The largest total weight is comparable to the negative logarithm
of the probability of no encounter throughout $[0,T]$. The constants
depend only on $k$ and the intensity bounds.
For a sequence of systems indexed by $n$, suppose
\[
 \sup_{n,\,|u|<k}\ \sum_{e\supseteq u}\ \prod_{x\in e\setminus u}\nu_x<\infty ,
\]
where $u$ includes the empty set. Then the same packing with $T=1$ tests
Skorokhod $J_1$ tightness of the count and of its parity. For
either process the criterion is uniform decay to zero of the
packing value on edges containing a type of rate above $L$ as
$L\to\infty$.

\subsection{A simple zero and the factor 147}\label{gaussian}

The residue in Section~\ref{start} counts factorizations and loses
the identities of the factors. We finish with a case where the
location of one complex zero recovers a prescribed factor pattern
up to a quantified exceptional set.

For \(\alpha\in\Z[\ii]\) write \(N\alpha=|\alpha|^2\).
List the norms of its prime factors as \(P_1,\ldots,P_k\), with
multiplicity. Consider the sum
\[
 G_\alpha(t)=\sum_{j\ne l}(P_j/P_l)^{\ii t/2}
       =F_\alpha(t)F_\alpha(-t)-k,\qquad
 F_\alpha(t)=\sum_{j=1}^k P_j^{\ii t/2}.
\]
Here the two indices must be distinct, even when the norms agree.
Since \(3,7\) remain prime in \(\Z[\ii]\), the factorization
\(147=3\cdot7^2\) gives
\[
 F_{147}(t)=3^{\ii t}+2\cdot7^{\ii t},\qquad
 t_0=\frac{\pi+\ii\log 2}{\log(7/3)},\qquad F_{147}(t_0)=0 .
\]
The ratio \(7/3\) fixes the real part of this zero. The two
copies of \(7\) account for the \(\log 2\) in its imaginary part.

On \(X\le N\alpha\le20X\) retain only \(2\le k\le4\).
Write \(\mathcal Z_X\) for the elements in this sample with a simple
zero of \(G_\alpha\) in \(|t-t_0|<X^{-1/8}\).
Write \(\mathcal P_X\) for those of the form \(147\varpi\)
with \(\varpi\) a Gaussian prime. By \Ser{38},
\begin{equation}\label{ginverse}
 \#(\mathcal Z_X\mathbin{\triangle}\mathcal P_X)
       \ll X^{31/32}(\log X)^3 .
\end{equation}
For the forward implication, multiplication of \(G_{147\varpi}\)
by \((N\varpi)^{\ii t/2}\) leaves \(F_{147}\) as the leading term
near \(t_0\). The simple zero moves by an amount of order
\(X^{-\im(t_0)/2}=o(X^{-1/8})\).
The converse uses a real projection of a logarithmic spiral.
At its unique minimum the ratio of the larger prime norm to the
smaller one is \(49/9\). Both middle factors must approach this
ratio relative to the same endpoint when the frequency span is
large. Counting all inexact choices gives a power saving.

Intersecting both sets in \eqref{ginverse} with the condition that
\(\alpha+2\) is prime can only decrease the symmetric difference.
Thus the zero test, together with this primality test, counts pairs
\(\varpi,147\varpi+2\) on the indicated annulus with the same
absolute error. A lower bound for either count larger in order than
this error would transfer to the other. Obtaining such a bound
remains a separate problem.

\section{Questions suggested by the comparisons}

The examples leave concrete questions about precision, choice of
observations and arithmetic cancellation.

\begin{enumerate}
\item For fixed nonintegral rational $s>1$, how rapidly can
$\min_{2\le d<d'\le D}|U_d(s)-U_{d'}(s)|$ tend to zero?
For $s=2$ this minimum vanishes once $D\ge125$. How close can
two \emph{distinct} values then be? Theorem~\ref{collision} gives
a lower bound $\zeta(2)^2D^{-4}$.
\item For two odd squarefree centres with the same number $r\ge7$
of prime factors, suppose \eqref{boolean} fails and the centres
are both divisible by three or both coprime to three.
Can commutators separate them at four generic points?
Proposition~\ref{fourlinear} rules out linear combinations alone.
\item For the Gaussian example in Section~\ref{gaussian}, which further
factor patterns occur if one admits a fifth prime factor? The proof
of \eqref{ginverse} uses the bound of four factors, counting
multiplicity, in the projection argument.
\item Can one save a fixed positive proportion of $2H_X$ in an
upper bound for the composite contribution $C_1(X)$ on infinitely
many intervals? The endpoint test of Corollary~\ref{endpoint}
gives an equivalent way to recognize the primes to keep. It gives
no frequency estimate for the event $Y(p)=2p$ at primes $p\ge7$.
\end{enumerate}

The residue at $6$ and $8$ forgets how often each prime occurs.
The imaginary part of $t_0$ in Section~\ref{gaussian} records the
multiplicity of $7$ through the factor $\log 2$. The choice of
observation thus affects the information we can recover even
before we ask how often a configuration occurs.

For ordinary twin primes, the five counts in Proposition~\ref{same}
agree exactly. For the Gaussian pairs, \eqref{ginverse} permits an
error. For example, if the number of elements passing the zero test
and the translate test were $\gg X/(\log X)^2$ along a sequence
$X\to\infty$, the Gaussian pair count would have the same lower
bound in order of magnitude along that sequence, since
\[
 \frac{X^{31/32}(\log X)^3}{X/(\log X)^2}
       =X^{-1/32}(\log X)^5\longrightarrow0 .
\]
This calculation identifies a sufficient estimate. The inversion
formula leaves the estimate open.

\subsection*{Finite checks}
\begingroup\small
The script \texttt{anc/check.py} checks examples in Sections 1--7,
including the two product witnesses and the rational ranks at
$X=61$. The script \texttt{anc/check\_profiles.py} checks the
first collision at $s=2$, the shorter rounding procedure, the
small endpoints and the column choices for the four-point test.
The script \texttt{anc/check\_lattice.py} uses integer row operations
to find $Y(p)$ independently for every prime $p\le19$ and compares
the two interval conventions through $X=2000$. All three programs
and their logs are in \texttt{anc/}. The tests
check finite identities and do not replace the analytic proofs.

\endgroup
\section*{Research direction, AI assistance and human review}
\begingroup\small
Rui Hao directed the research on the complex geometry of integers and the recovery of arithmetic information from analytic data. He selected the scope of this survey and requested the proof review and verification programs.

OpenAI's ChatGPT and Codex assisted with the synthesis of the papers, proofs, reference checks, computational verification and drafting. The proof review covered normalized jumps, the four-point rank test and the prime-pair counts. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\endgroup
\clearpage
\renewcommand{\bibliofont}{\small}


\begin{thebibliography}{38}
\setlength{\itemsep}{4pt}
\bibitem{p1}
R.~Hao, \emph{Joint differential independence and natural boundaries for dilates of higher divisor series},
\href{https://hexagonmath.org/abs/2612.11060v2}{Hexagon 2612.11060v2} (2026).

\bibitem{p2}
R.~Hao, \emph{A rank criterion for divisor counts of polynomial values},
\href{https://hexagonmath.org/abs/2612.11072v2}{Hexagon 2612.11072v2} (2026).

\bibitem{p3}
R.~Hao, \emph{Sharp $p$-variation of Davenport series and a compensated divisor boundary},
\href{https://hexagonmath.org/abs/2612.11084v1}{Hexagon 2612.11084v1} (2026).

\bibitem{p4}
R.~Hao, \emph{The vertical growth of a divisor Lambert series at irrational points},
\href{https://hexagonmath.org/abs/2612.11095v1}{Hexagon 2612.11095v1} (2026).

\bibitem{p5}
R.~Hao, \emph{Differential independence of algebraic pullbacks of a divisor cotangent kernel},
\href{https://hexagonmath.org/abs/2612.11097v1}{Hexagon 2612.11097v1} (2026).

\bibitem{p6}
R.~Hao, \emph{Pole sets of iterated divisor kernels, rational substitutions and twin-prime counts},
\href{https://hexagonmath.org/abs/2612.11099v1}{Hexagon 2612.11099v1} (2026).

\bibitem{p7}
R.~Hao, \emph{Sharp phase recovery and isospectral sums of flat line bundles on the square torus},
\href{https://hexagonmath.org/abs/2612.11228v1}{Hexagon 2612.11228v1} (2026).

\bibitem{p8}
R.~Hao, \emph{Optimal residue sampling and linear differential identities for periodic divisor sums},
\href{https://hexagonmath.org/abs/2612.11252v1}{Hexagon 2612.11252v1} (2026).

\bibitem{p9}
R.~Hao, \emph{Sharp coefficient bounds for Hilbert's series and ordered factorizations},
\href{https://hexagonmath.org/abs/2612.11266v1}{Hexagon 2612.11266v1} (2026).

\bibitem{p10}
R.~Hao, \emph{Periodic filters for a divisor kernel and differential relations among truncated Fourier transforms},
\href{https://hexagonmath.org/abs/2612.11277v1}{Hexagon 2612.11277v1} (2026).

\bibitem{p11}
R.~Hao, \emph{Simultaneous product representations by affine linear forms},
\href{https://hexagonmath.org/abs/2612.11306v1}{Hexagon 2612.11306v1} (2026).

\bibitem{p12}
R.~Hao, \emph{Prescribed orderings of divisor counts along powers},
\href{https://hexagonmath.org/abs/2612.11316v1}{Hexagon 2612.11316v1} (2026).

\bibitem{p13}
R.~Hao, \emph{Three base points and commutator ranks of divisor monodromy},
\href{https://hexagonmath.org/abs/2612.11322v1}{Hexagon 2612.11322v1} (2026).

\bibitem{p14}
R.~Hao, \emph{A transition law for nonreal zeros of a divisor interpolation series},
\href{https://hexagonmath.org/abs/2612.11331v1}{Hexagon 2612.11331v1} (2026).

\bibitem{p15}
R.~Hao, \emph{Tangential phases of matrix transport at a dense set of rational singularities},
\href{https://hexagonmath.org/abs/2612.11360v1}{Hexagon 2612.11360v1} (2026).

\bibitem{p16}
R.~Hao, \emph{Arithmetic pullbacks on the punctured plane and divisor counts along translates},
\href{https://hexagonmath.org/abs/2612.11365v1}{Hexagon 2612.11365v1} (2026).

\bibitem{p17}
R.~Hao, \emph{Unconditional convergence rates for B\'aez-Duarte projections},
\href{https://hexagonmath.org/abs/2612.11375v1}{Hexagon 2612.11375v1} (2026).

\bibitem{p18}
R.~Hao, \emph{Finite product lattices of shifted integers and prime constellations},
\href{https://hexagonmath.org/abs/2612.11385v1}{Hexagon 2612.11385v1} (2026).

\bibitem{p19}
R.~Hao, \emph{Moving divisor cutoffs on shifted primes at the square-root scale},
\href{https://hexagonmath.org/abs/2612.11839v1}{Hexagon 2612.11839v1} (2026).

\bibitem{p20}
R.~Hao, \emph{Commutator ranks of divisor monodromy under exchange of two prime exponents},
\href{https://hexagonmath.org/abs/2612.11847v1}{Hexagon 2612.11847v1} (2026).
\clearpage
\bibitem{p21}
R.~Hao, \emph{Local algebraic independence of $q$-zeta functions on the unit circle and radial orders at roots of unity},
\href{https://hexagonmath.org/abs/2612.11877v1}{Hexagon 2612.11877v1} (2026).

\bibitem{p22}
R.~Hao, \emph{Torsion in finite product lattices of shifted integers},
\href{https://hexagonmath.org/abs/2612.11931v1}{Hexagon 2612.11931v1} (2026).

\bibitem{p23}
R.~Hao, \emph{Periodicity of the shortest coefficient test for twisted divisor sums},
\href{https://hexagonmath.org/abs/2612.11941v1}{Hexagon 2612.11941v1} (2026).

\bibitem{p24}
R.~Hao, \emph{Differential independence of weighted divisor series with primitive characters},
\href{https://hexagonmath.org/abs/2612.12045v1}{Hexagon 2612.12045v1} (2026).

\bibitem{p25}
R.~Hao, \emph{Joint laws for torsion in product lattices of shifted integers},
\href{https://hexagonmath.org/abs/2612.12052v1}{Hexagon 2612.12052v1} (2026).

\bibitem{p26}
R.~Hao, \emph{Conformal components and real preimage lengths for a divisor kernel at twin-prime centres},
\href{https://hexagonmath.org/abs/2612.12060v1}{Hexagon 2612.12060v1} (2026).

\bibitem{p27}
R.~Hao, \emph{Radial regularity and multiplicative rigidity of integer sets},
\href{https://hexagonmath.org/abs/2612.12090v1}{Hexagon 2612.12090v1} (2026).

\bibitem{p28}
R.~Hao, \emph{Joint winding numbers and root covers of divisor phases},
\href{https://hexagonmath.org/abs/2612.12103v1}{Hexagon 2612.12103v1} (2026).

\bibitem{p29}
R.~Hao, \emph{Faithful monodromy of rank-two connections on the Gaussian lattice},
\href{https://hexagonmath.org/abs/2612.12110v1}{Hexagon 2612.12110v1} (2026).

\bibitem{p30}
R.~Hao, \emph{A product basis for multiple $q$-zeta values in odd weight and depth two},
\href{https://hexagonmath.org/abs/2612.12115v1}{Hexagon 2612.12115v1} (2026).

\bibitem{p31}
R.~Hao, \emph{One-parameter faithful monodromy on the punctured Gaussian lattice},
\href{https://hexagonmath.org/abs/2612.12256v1}{Hexagon 2612.12256v1} (2026).

\bibitem{p32}
R.~Hao, \emph{Joint limits of Gaussian divisor phases and an obstruction to simultaneous root covers},
\href{https://hexagonmath.org/abs/2612.12434v1}{Hexagon 2612.12434v1} (2026).

\bibitem{p33}
R.~Hao, \emph{Holonomy and the Yang--Mills equation for projections defined by divisor sums},
\href{https://hexagonmath.org/abs/2612.12442v1}{Hexagon 2612.12442v1} (2026).

\bibitem{p34}
R.~Hao, \emph{Small points on quadratic twists with prescribed large prime factors},
\href{https://hexagonmath.org/abs/2612.12455v1}{Hexagon 2612.12455v1} (2026).

\bibitem{p35}
R.~Hao, \emph{Differential independence of rank-four Vafa--Witten series at rational scales},
\href{https://hexagonmath.org/abs/2612.12677v1}{Hexagon 2612.12677v1} (2026).

\bibitem{p36}
R.~Hao, \emph{The cost of integer dilations in Nyman--Beurling approximation},
\href{https://hexagonmath.org/abs/2612.12689v1}{Hexagon 2612.12689v1} (2026).

\bibitem{p37}
R.~Hao, \emph{Fractional packings and path tightness for hypergraph counts in birth and death processes},
\href{https://hexagonmath.org/abs/2612.12745v1}{Hexagon 2612.12745v1} (2026).

\bibitem{p38}
R.~Hao, \emph{Recovering Gaussian prime-pair counts from the zeros of divisor exponential sums},
\href{https://hexagonmath.org/abs/2612.12765v1}{Hexagon 2612.12765v1} (2026).
\end{thebibliography}
\end{document}